\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amssymb,booktabs,seqsplit,graphicx}\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdftitle={An improved lower bound for the reverse Sidorenko constant via lattice discs},pdfauthor={Benoit Vignali}]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\newcommand{\KBEST}{1.1426}
\newcommand{\PSIBEST}{1.1401}
\newcommand{\NBEST}{293}
\newcommand{\SHAPEBEST}{$D_{90}$}
\newcommand{\RBEST}{90}
\newcommand{\NSTEPS}{3}
\newcommand{\NFINAL}{18752}
\newcommand{\NIDEALSBEST}{$6.8\cdot10^{10}$}
\newcommand{\EBESTA}{853412983056466540338529304}
\newcommand{\EBESTK}{280}
\newcommand{\EBESTDIGITS}{307}
\newcommand{\MMAXEXACT}{14}
\newcommand{\PSIQTHIRTEEN}{1.1230}
\newcommand{\EQTWELVE}{245453514898186680419121069998536064332182709269658872451097895720182719683980797062057064465115469842142514109793775503433269917}
\newcommand{\EQTHIRTEEN}{3751084296624982071237599479727616150538152011554193589651990456238334632558240794038544360932127517252251636095110832959836053460527641673943959324582708771}
\newcommand{\EQFOURTEEN}{84216582151903158717877765389339879600468881221922535189447597738702174082776448367510399954367014673948910004200362881366318082486201396142684900193134254782478850663436825830615719494010}
\newcommand{\PSIQFOURTEENUP}{1.1266}
\newcommand{\PSIQFIFTEENCOMP}{1.12969}
\newcommand{\PSIQLIST}{1.0102, 1.0296, 1.0485, 1.0642, 1.0769, 1.0873, 1.0959, 1.1031, 1.1092, 1.1145, 1.1190, 1.1230, 1.1265}
\newcommand{\WPSI}[1]{\csname wpsi#1\endcsname}\newcommand{\WID}[1]{\csname wid#1\endcsname}\newcommand{\WKAPPA}[1]{\csname wkappa#1\endcsname}
\expandafter\def\csname wpsiQ12\endcsname{1.1190}
\expandafter\def\csname wkappaQ12\endcsname{1.1232}
\expandafter\def\csname widQ12\endcsname{$1.7\cdot10^{7}$}
\expandafter\def\csname wpsiQ13\endcsname{1.1230}
\expandafter\def\csname wkappaQ13\endcsname{1.1267}
\expandafter\def\csname widQ13\endcsname{$6.8\cdot10^{7}$}
\expandafter\def\csname wpsiQ14\endcsname{1.1265}
\expandafter\def\csname wkappaQ14\endcsname{1.1299}
\expandafter\def\csname widQ14\endcsname{$2.7\cdot10^{8}$}
\expandafter\def\csname wpsiQ15\endcsname{1.1296}
\expandafter\def\csname wkappaQ15\endcsname{1.1327}
\expandafter\def\csname widQ15\endcsname{$1.1\cdot10^{9}$}
\expandafter\def\csname wpsidisc58\endcsname{1.1304}
\expandafter\def\csname wkappadisc58\endcsname{1.1339}
\expandafter\def\csname widdisc58\endcsname{$3.9\cdot10^{8}$}
\expandafter\def\csname wpsidisc72\endcsname{1.1341}
\expandafter\def\csname wkappadisc72\endcsname{1.1371}
\expandafter\def\csname widdisc72\endcsname{$3.3\cdot10^{9}$}
\expandafter\def\csname wpsidisc80\endcsname{1.1363}
\expandafter\def\csname wkappadisc80\endcsname{1.1391}
\expandafter\def\csname widdisc80\endcsname{$7.5\cdot10^{9}$}
\expandafter\def\csname wpsidisc90\endcsname{1.1401}
\expandafter\def\csname wkappadisc90\endcsname{1.1426}
\expandafter\def\csname widdisc90\endcsname{$6.8\cdot10^{10}$}
\expandafter\def\csname wpsidiscH65\endcsname{1.1327}
\expandafter\def\csname wkappadiscH65\endcsname{1.1359}
\expandafter\def\csname widdiscH65\endcsname{$1.2\cdot10^{9}$}
\newcommand{\WROWS}{$Q_{12}$ & 144 & $1.7\cdot10^{7}$ & $1.1190$ & $1.1232$ \\
$Q_{13}$ & 169 & $6.8\cdot10^{7}$ & $1.1230$ & $1.1267$ \\
$Q_{14}$ & 196 & $2.7\cdot10^{8}$ & $1.1265$ & $1.1299$ \\
$Q_{15}$ & 225 & $1.1\cdot10^{9}$ & $1.1296$ & $1.1327$ \\
$D_{58}$ & 185 & $3.9\cdot10^{8}$ & $1.1304$ & $1.1339$ \\
$D^{\ast}_{65}$ & 208 & $1.2\cdot10^{9}$ & $1.1327$ & $1.1359$ \\
$D_{72}$ & 225 & $3.3\cdot10^{9}$ & $1.1341$ & $1.1371$ \\
$D_{80}$ & 249 & $7.5\cdot10^{9}$ & $1.1363$ & $1.1391$ \\
$D_{90}$ & 293 & $6.8\cdot10^{10}$ & $1.1401$ & $1.1426$ \\}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Pb}{\overline{P}}
\title[Improved lower bound for the reverse Sidorenko constant]{An improved lower bound for the reverse Sidorenko constant via lattice discs}
\author{Benoit Vignali}
\address{Independent researcher, France}
\urladdr{https://orcid.org/0009-0007-3541-4077}
\subjclass[2020]{06A07 (primary); 05A16, 68R05}
\keywords{linear extensions, two-dimensional posets, Sidorenko inequality, computer-assisted proof}
\begin{document}
\begin{abstract}We prove that the reverse Sidorenko constant $\kappa$, the growth rate of $\max_P e(P)e(\overline{P})/n!$ over two-dimensional posets $P$ on $n$ elements with conjugate $\overline{P}$, satisfies $\kappa > 1.1426$, improving the bound $1.123$ of Bollob\'as, Brightwell and Sidorenko (1999). We start with a light-cone order on a 293-point disc in the square lattice and apply a four-copy construction three times. The proof is computer-assisted: a dynamic program over order ideals, with rounding errors controlled in any rounding mode, bounds the number of linear extensions of the disc from below, and the final inequality is checked in exact integer arithmetic. We also give exact counts of linear extensions for the Bollob\'as--Brightwell--Sidorenko half-grids of side lengths 13 and 14.\end{abstract}
\maketitle

\section{Introduction}
How large can the product of the numbers of linear extensions of a poset and of its conjugate be?
A poset is \emph{two-dimensional} if it has dimension at most two, that is, if it is the intersection
$L_1\cap L_2$ of two linear orders. Its \emph{conjugate} is $\Pb=L_1\cap L_2^{\mathrm{rev}}$; two distinct
elements are comparable in exactly one of $P$ and $\Pb$. The conjugate depends on the realizer, but its
number of linear extensions does not~\cite[Corollary~9]{Sid91}. Write $e(P)$ for the number of linear extensions of $P$.
Sidorenko~\cite[Corollary~12]{Sid91} proved $e(P)\,e(\Pb)\ge n!$ for $n$-element $P$, with equality exactly for
series--parallel orders, and Bollob\'as, Brightwell and Sidorenko~\cite[Theorem~10]{BBS99} proved the reverse bound
\[ e(P)\,e(\Pb)\le(1+o(1))\,n!\,(\pi/2)^n\sqrt{2/(\pi n)} . \]
Following~\cite{BBS99,CP25}, put $\mu(n)=\max_{|P|=n}e(P)\,e(\Pb)$, the maximum being over
two-dimensional posets, and
\[ \psi(P)=\Bigl(\frac{e(P)\,e(\Pb)}{n!}\Bigr)^{1/n},\qquad
   \kappa=\lim_{n\to\infty}\Bigl(\frac{\mu(n)}{n!}\Bigr)^{1/n}=\sup_P\psi(P) \]
(the limit exists by \cref{lem:sum}). We call $\kappa$ the \emph{reverse Sidorenko constant}, after the reverse of
Sidorenko's inequality $e(P)e(\Pb)\ge n!$; it is unrelated to Sidorenko's conjecture on graph homomorphisms. Sidorenko~\cite[\S4, p.~338]{Sid91} already used a recursive construction on four copies of a
self-conjugate four-element order to obtain posets with $e(P)e(\Pb)>n!$. Bollob\'as, Brightwell and Sidorenko computed $\psi$
for their half-grids $Q_m$ ($m^2$ elements) up to $m=12$ \cite[Table~1, p.~333]{BBS99}, found
$\psi(Q_{12})\approx1.11907$, and amplified it by the four-copy construction, which they credit to
Sidorenko, to $\kappa\ge\psi(Q_{12})g(144)g(576)\cdots\simeq1.123$ (\cite[p.~333]{BBS99}, where the factor is called $f$; in the notation of \cref{lem:subst},
$g(n)=\beta(N,n)^{1/(4n)}$); they add that they ``tend to believe'' that $\kappa<1.2$. Chan and Pak~\cite[Question~5.7]{CP25} trace the question of determining $\kappa$ to Bollob\'as, Brightwell
and Sidorenko (they state it with a $\limsup$, in the setting of their Theorem~5.6) and record $1.123<\kappa\le\pi/2$ as the state of the art.

\begin{theorem}[lower bound from a lattice disc]\label{thm:main} The reverse Sidorenko constant satisfies $\kappa>\KBEST$.\end{theorem}

\begin{theorem}[exact counts for half-grids]\label{thm:table} The numbers $e(Q_{13})$ and $e(Q_{14})$ are the integers listed in
\cref{app:exact} (proof in \cref{sec:count}); in particular $\psi(Q_{13})>\PSIQTHIRTEEN$.\end{theorem}

For the \NBEST-point lattice disc $D_{\RBEST}$ we obtain $\psi(D_{\RBEST})>\PSIBEST$, and \NSTEPS{} applications of the
four-copy construction then give $\kappa>\KBEST$. Applied to the original half-grid $Q_{12}$, the same \NSTEPS{} steps
give $\kappa>\WKAPPA{Q12}$; with this amplification \cref{thm:table} alone already improves the 1999 bound
(\cref{tab:main}). The half-grids $Q_m$ are square regions of the lattice with the light-cone order. The disc $D_{58}$ has
fewer points than $Q_{14}$ yet a larger certified value of $\psi$; at comparable computational cost, the evidence
in favor of discs is numerical (\cref{sec:shapes}). Both theorems are computer-assisted. For \cref{thm:main} the certificate
is one explicit integer $E\le e(P)$, obtained by a dynamic program whose rounding errors are controlled
in any rounding mode, and one inequality between integers checked exactly (\cref{sec:proof}).

\emph{Plan.} \Cref{sec:lemmas} gives two elementary lemmas (ordinal sums and substitution),
\cref{sec:lattice} the lattice orders and their conjugates, \cref{sec:count} the counting method, its
error control and the proof of \cref{thm:table}, \cref{sec:shapes} the choice of shapes, \cref{sec:proof} the proof of \cref{thm:main},
and \cref{sec:remarks} remarks and open questions. \Cref{app:exact} lists the certified integers.

\section{Two elementary lemmas}\label{sec:lemmas}
All posets are finite, non-empty and two-dimensional. A statement $\overline{X}\cong Y$ below refers to the
conjugate given by the realizer built in the proof; this is enough, since $e(\overline X)$ does not depend on the
realizer.
\begin{lemma}[ordinal sums]\label[lemma]{lem:sum}
Let $P\oplus Q$ denote the ordinal sum of $P$ ($n$ elements) and $Q$ ($m$ elements), every element of
$P$ lying below every element of $Q$. Then $\overline{P\oplus Q}\cong\Pb+\overline{Q}$ (disjoint union)
and $\psi(P\oplus Q)^{n+m}=\psi(P)^n\psi(Q)^m$. Consequently $\lim_n(\mu(n)/n!)^{1/n}$ exists and equals
$\sup_P\psi(P)$; in particular $\kappa\ge\psi(P)$ for every $P$.
\end{lemma}
\begin{proof}
Concatenating realizers of $P$ and $Q$ gives a realizer of $P\oplus Q$, and reversing the second order
gives $\Pb+\overline Q$: pairs inside $P$ or inside $Q$ keep their status, and a pair across is
comparable in $P\oplus Q$ and incomparable in $\Pb+\overline Q$. Now $e(P\oplus Q)=e(P)e(Q)$ and
$e(\Pb+\overline Q)=\binom{n+m}{n}e(\Pb)e(\overline Q)$, and the binomial coefficient cancels against
$(n+m)!/(n!\,m!)$. Taking maximizers $P$ and $Q$ gives $a_{n+m}\ge a_n+a_m$ for $a_n=\log(\mu(n)/n!)$, and
$a_n\le n\log(\pi/2)+O(1)$ by the reverse bound. By Fekete's lemma $a_n/n$ converges to $\sup_n a_n/n$, and
$\sup_n a_n/n=\sup_P\log\psi(P)$ by definition of $\mu$.
\end{proof}

\begin{lemma}[substitution]\label[lemma]{lem:subst}
Let $R$ have $r$ elements and $P$ have $n$ elements, and let $R[P]$ be obtained by replacing each $a\in R$
by a copy $P_a$ of $P$, with $x\in P_a$ below $y\in P_b$ for $a\prec_R b$. Then $R[P]$ is
two-dimensional, $\overline{R[P]}\cong\overline R[\Pb]$, $e(R[P])=e(R[C_n])\,e(P)^r$ where $C_n$ is an
$n$-chain, and
\[ \psi(R[P])=\psi(P)\,\beta(R,n)^{1/(rn)},\qquad
   \beta(R,n)=\frac{e(R[C_n])\,e(\overline R[C_n])\,(n!)^r}{(rn)!}\ \ge 1 .\]
\end{lemma}
\begin{proof}
If $R=U_1\cap U_2$ and $P=V_1\cap V_2$, the lexicographic orders $U_1[V_1]$ and $U_2[V_2]$ (blocks ordered by
$U_k$, each block by $V_k$) realize $R[P]$, and reversing the second one reverses both the blocks and their
interiors, which realizes $\overline R[\Pb]$. A linear extension of $R[P]$ is the same as the word recording
which copy occupies each position, which is a linear extension of $R[C_n]$ (the $k$-th occurrence of $a$
being the $k$-th element of chain $a$), together with a linear extension of each copy; this is a bijection
because relations between copies depend only on the copies. Apply this to $R$ and to $\overline R$.
Finally $\beta(R,n)=\psi(R[C_n])^{rn}\ge1$ by Sidorenko's inequality, because the conjugate of $R[C_n]$ is
$\overline R[A_n]$, with $A_n$ an antichain, and $e(\overline R[A_n])=e(\overline R[C_n])(n!)^r$.
\end{proof}
Let $N$ be the four-element order $a<b$, $c<d$, $a<d$; then $\overline N\cong N$. For this order the lemma
gives the computation of~\cite[p.~333]{BBS99},
$e(N[C_n])=e(\overline N[C_n])=\tfrac12\binom{4n}{2n}+\tfrac12\binom{2n}{n}^2$: among the interleavings of
the two chains $a,b$ and $c,d$ of length $2n$, the forbidden ones (the first element of $d$ before the last
of $a$) and their mirror images are equally many, and the remaining ones are counted by $\binom{2n}{n}^2$.
By Stirling's formula $\beta(N,n)\sim\sqrt{\pi n}/(4\sqrt2)$, so $\beta(N,n)^{1/(4n)}=1+O(\log n/n)$.

\section{Lattice orders}\label{sec:lattice}
For a finite set $S\subset\mathbb Z^2$, with coordinates $(u,v)$, let $P_S$ be the order on $S$
given, for $x\ne y$, by
\[ x\prec y \quad\text{when}\quad u_x\le u_y\ \text{and}\ v_x<v_y . \]
It is $L_1\cap L_2$, with $L_1$ lexicographic in $(u,v)$ and $L_2$ lexicographic in $(v,-u)$.
Its conjugate is given by $u_x<u_y$ and $v_x\ge v_y$.
\begin{lemma}[conjugates]\label[lemma]{lem:conj}
The conjugate of $P_S$ is isomorphic to $P_{\varphi(S)}$, where $\varphi(u,v)=(-v,u)$. In the coordinates $u=j-i$, $v=j+i$ the
map $\varphi$ is the rotation $(i,j)\mapsto(j,-i)$ by a quarter turn. Hence, if $S$ is invariant under this
rotation up to a translation, then $\overline{P_S}\cong P_S$ and $e(\overline{P_S})=e(P_S)$.
\end{lemma}
\begin{proof}
For $x\neq y$, the conditions $u_x<u_y$ and $v_x\ge v_y$ say that $-v_x\le-v_y$ and $u_x<u_y$, which is
the relation of $P_{\varphi(S)}$ between $\varphi(x)$ and $\varphi(y)$. In the coordinates $(i,j)$ one has
$\varphi(j-i,j+i)=(-(j+i),\,j-i)$, which is the point with coordinates $(i',j')=(j,-i)$. Finally $P_S$
is unchanged by translations of $S$.
\end{proof}
The half-grid of~\cite{BBS99} is $Q_m=P_S$ with $S=\{(j-i,j+i):1\le i,j\le m\}$. The disc of
parameter $r$ is $D_r=P_S$ with $S=\{(j-i,j+i):i^2+j^2\le r\}$, centered at a lattice point, and
$D^\ast_r$ is the disc centered at the center of a cell, $S=\{(j-i,j+i):(2i-1)^2+(2j-1)^2\le 4r\}$.
The maps $(i,j)\mapsto(j,m+1-i)$, $(j,-i)$ and $(j,1-i)$ preserve these three sets, so all of them satisfy
the hypothesis of \cref{lem:conj}. \Cref{fig:disc} shows the order of $D_{10}$ seen from its center: the
elements above it fill a quarter-plane bounded by the two diagonals, closed on one side and open on the other.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.62\textwidth,alt={In a 37-point disc, upward triangles, to the right of the central star x, are above x; downward triangles, to the left, are below x. Open circles are incomparable with x. The upper right diagonal is included, the lower right excluded.}]{disc_order.pdf}
\caption{The disc $D_{10}$ (37 lattice points $(i,j)$ with $i^2+j^2\le10$, drawn with $j$ across and
$i$ upwards) and its order seen from the center $x$. Dashed lines are the diagonals $j=i$ and $j=-i$.
Points on the upper right diagonal are above $x$; points on the lower right diagonal are incomparable
to it.}
\label{fig:disc}
\end{figure}

\section{Counting}\label{sec:count}
The number $e(P)$ is the number of maximal chains of the lattice of order ideals:
$f(\emptyset)=1$, $f(I)=\sum_{x}f(I\setminus\{x\})$ over the maximal elements $x$ of $I$, and $e(P)=f(P)$.
For the three families of \cref{sec:lattice} the values of $u$ form an interval and, on each line
$u=\mathrm{const}$, the points form an arithmetic progression in $v$ with step $2$, totally ordered. Each
ideal is therefore encoded by a vector of heights $(k_t)$, one per line, and a direct check shows that a vector
encodes an ideal precisely when no selected $v$ exceeds any omitted $v$ on an earlier line. The highest
selected point on a nonempty line is maximal precisely when no later line has a selected point with a larger $v$.
Ideals of each size are ranked lexicographically, so that only two consecutive sizes are kept in memory;
the largest computation (\cref{tab:main}) visits \NIDEALSBEST{} ideals. The values of $v$ are translated to
start at $1$ before the computation.

\begin{lemma}[rounding]\label[lemma]{lem:round}
Let $\hat f$ be the value of the recursion computed in binary64 floating point, in any rounding mode and
without overflow, and let $L$ be the number of lines. Then
$(1-\varepsilon)^{nL}\,e(P)\le\hat f(P)\le(1+\varepsilon)^{nL}\,e(P)$, where $\varepsilon=2^{-52}$.
\end{lemma}
\begin{proof}
Every operation is an addition of two non-negative numbers, which in any rounding mode is exact up to a
factor in $[1-\varepsilon,1+\varepsilon]$. The value of an ideal of size $s$ is a sum of at most $L$ values of ideals
of size $s-1$, added one by one, so by induction on $s$ the computed value lies between $(1-\varepsilon)^{sL}$ and
$(1+\varepsilon)^{sL}$ times the exact one.
\end{proof}
The runs request rounding towards $-\infty$, but nothing below depends on whether this mode was in force.
No overflow occurs: adding a non-negative number never decreases a computed value, so every computed value
is at most $\hat f(P)$, which is below $10^{307}$, hence below the largest binary64 number, in all our runs
(this excludes also a saturated overflow under directed rounding).
We do not rely on the rounding mode: from the printed value $\hat x$ of $\hat f(P)$ we take
\[ E=\bigl\lfloor \hat x\,(1-2\cdot10^{-11})\bigr\rfloor , \]
which is at most $e(P)$ by \cref{lem:round}, since $nL\le10^4$ for every certified computation and the
decimal output has a relative error below $10^{-16}$. Every certified run is a single run without
restart from a checkpoint.

\emph{Proof of \cref{thm:table}.} Exact values of $e(Q_m)$ for $11\le m\le\MMAXEXACT$ are obtained modulo the twelve largest primes below $2^{62}$ and
reconstructed by the Chinese remainder theorem. The reconstruction is unique because the product $M$ of
the moduli ($M>2^{743}$) exceeds an integer upper bound $U\ge e(Q_m)$, namely the multinomial coefficient
$(m^2)!/(m!)^m$ (the rows $i=\mathrm{const}$ of $Q_m$ are chains), and the result lies in the enclosure
$[(1+\varepsilon)^{-nL}\hat f,(1-\varepsilon)^{-nL}\hat f]$ given by \cref{lem:round} from a floating-point run. For $m\le10$ the
values come from a program in exact integer arithmetic. The integers for $m=12,13,14$ are listed in
\cref{app:exact}, and $\psi(Q_{13})>\PSIQTHIRTEEN$ is checked from $e(Q_{13})$ in exact integer arithmetic.

\emph{Checks.} Three independent programs (generic ideals with Python integers; the line structure in C;
generic hashing of ideals in C, which also computes the conjugate directly) agree on all of Table~1
of~\cite{BBS99}, on $580$ random cases, and on the residues of $e(Q_{13})$, $e(Q_{14})$ and of their
conjugates. The layered program used for the discs reproduces the line program bit for bit on $Q_m$
for $m\in\{5,8,10,12\}$. Every number of ideals in \cref{tab:main} is recomputed by a second method: an
ideal is determined by the antichain of its maximal elements, and antichains are counted by a recursion
over their last element.

\section{Shapes}\label{sec:shapes}
\Cref{tab:main} lists the certified values. Two comparisons motivate the use of discs. The disc $D_{58}$
has fewer elements than $Q_{14}$ and $\psi(D_{58})>\WPSI{disc58}>\PSIQFOURTEENUP>\psi(Q_{14})$, the last inequality
from the exact value of $e(Q_{14})$. With about the same number of ideals (\WID{discH65} against
\WID{Q15}), the certified bound $\psi(D^\ast_{65})>\WPSI{discH65}$ is larger than the value
$\PSIQFIFTEENCOMP$ (truncated) computed for $Q_{15}$; we did not certify an upper bound for $\psi(Q_{15})$, so this
second comparison is an observation. Ellipses with axis ratios from $0.7$ to $1.4$ did not do better than
discs at equal cost in our exploration. None of this is used in the proof.

\begin{table}[htbp]
\centering
\caption{Certified lower bounds. For each poset $P$ (half-grid $Q_m$, disc $D_r$ centered at a lattice point,
disc $D^\ast_r$ centered at the center of a cell; \cref{sec:lattice}): number of elements $n$, number of order
ideals, a lower bound on $\psi(P)$, and the lower bound on $\kappa$ after \NSTEPS{} steps of the four-copy construction
$P\mapsto N[P]$, with $N$ the four-element order of \cref{sec:lemmas}. The last row gives \cref{thm:main}. For each row the two bounds are checked in exact integer arithmetic from a certified
integer $E\le e(P)$, exact for $Q_{12}$, $Q_{13}$, $Q_{14}$ and obtained as in \cref{sec:count} otherwise;
the numbers of ideals are checked by two methods and rounded.}
\label{tab:main}
\begin{tabular}{lrrcc}
\toprule
$P$ & $n$ & ideals & $\psi(P)>$ & $\kappa>$ \\
\midrule
\WROWS
\bottomrule
\end{tabular}
\end{table}

\section{Proof of the main theorem}\label{sec:proof}
\begin{proposition}[computer-assisted]\label[proposition]{prop:cert}
Let $P=$ \SHAPEBEST{}, with $n=\NBEST$ elements. Then $e(P)=e(\Pb)\ge E$, where $E$ is the
\EBESTDIGITS-digit integer of \cref{app:exact}.
\end{proposition}
The bound comes from the layered dynamic program of \cref{sec:count}, made independent of the rounding
mode by \cref{lem:round}, and $e(\Pb)=e(P)$ by \cref{lem:conj}.
\begin{proof}[Proof of \cref{thm:main}]
Put $P_0=P$, $P_{k+1}=N[P_k]$ and $n_k=4^kn$. By \cref{lem:subst} the conjugate of $P_{k+1}$ is
isomorphic to $\overline N[\overline{P_k}]$, hence to $N[P_k]$ by induction, and
$e(P_{k+1})=\bigl(\tfrac12\binom{4n_k}{2n_k}+\tfrac12\binom{2n_k}{n_k}^2\bigr)e(P_k)^4$.
Starting from $E$ this gives an integer $E_{\NSTEPS}\le e(P_{\NSTEPS})=e(\overline{P_{\NSTEPS}})$, and we check
$E_{\NSTEPS}^2\cdot10^{4s}>t^{s}\,s!$ with $s=\NFINAL$ and $t/10^4=\KBEST$, in exact integer arithmetic.
Hence $\psi(P_{\NSTEPS})>\KBEST$, and $\kappa\ge\psi(P_{\NSTEPS})$ by \cref{lem:sum}. The ratio of the two
sides is about $1.279$, so the conclusion would survive an error of $0.19\%$ in $E$ (it enters to the
power $2\cdot4^{3}$).
\end{proof}

\section{Remarks and open questions}\label{sec:remarks}
\begin{remark}
For $2\le m\le\MMAXEXACT$ the values $\psi(Q_m)$, rounded down to four decimals, are \PSIQLIST; they
increase in this range. We do not know their limit. The guess $\kappa<1.2$ of~\cite{BBS99} and the
upper bound $\pi/2$ are untouched.
\end{remark}
\begin{remark}
\Cref{lem:subst} also applies to posets $R$ other than $N$. For instance the five-element order given by the
permutation $(2,4,1,5,3)$ ($i\prec j$ when $i<j$ and $p_i<p_j$) gives a slightly larger factor
$\beta(R,n)^{1/(rn)}$ than $N$ at $n=12$; we did not pursue this. In our computations the largest gains came from larger
witnesses, whose size is limited by the number of ideals; in \cref{tab:main} this number roughly quadruples
from $Q_m$ to $Q_{m+1}$.
\end{remark}
\begin{remark}
The values of $\psi$ for large lattice discs might be described by a variational problem, as for limit
shapes of Young tableaux. Proving such a limit would give a lower bound for $\kappa$ without large
computations; we leave this open.
\end{remark}

\appendix
\section{Certified integers}\label[appendix]{app:exact}
\begin{flushleft}
$E=\EBESTA\cdot10^{\EBESTK}$ (the integer $E$ of \cref{prop:cert}, with \EBESTDIGITS{} digits)\\[6pt]
$e(Q_{12})={}$\texttt{\expandafter\seqsplit\expandafter{\EQTWELVE}}\\[6pt]
$e(Q_{13})={}$\texttt{\expandafter\seqsplit\expandafter{\EQTHIRTEEN}}\\[6pt]
$e(Q_{14})={}$\texttt{\expandafter\seqsplit\expandafter{\EQFOURTEEN}}
\end{flushleft}
The programs, the input files, the outputs and the certificates are archived on Zenodo,
\href{https://doi.org/10.5281/zenodo.25327694}{doi:10.5281/zenodo.25327694}. The archive contains the counting programs with their build commands, the input line files, the raw outputs and
logs, the CRT moduli and residues, the certificates and a manifest of SHA-256 hashes. The certificate script
regenerates the point set from its definition and compares its line file byte for byte with the input. It
checks the line, element and ideal counts in the output header, recomputing the ideal count independently.
It rejects inconsistent runs and any run resumed from a checkpoint. It then computes $E$ from the output and
checks both inequalities of \cref{tab:main} using only integer arithmetic.
The two final integer inequalities (for $D_{90}$ and for $N^3[D_{90}]$, with $E$ as above) were also
checked by the kernel of the Lean~4 proof assistant (v4.36.0, no axioms) and by the independent checker
nanoda; this covers the arithmetic only, not the inequality $E\le e(D_{90})$.

\section*{Use of AI tools}
The search for witnesses, the proofs, the programs and the text were produced with an AI system
(Claude Opus~5.5, Anthropic), under the author's direction. The text was then checked in several AI reviews
(ChatGPT, \mbox{OpenAI}, and a separate Claude session). The note has not been reviewed by a human specialist; the numerical claims rest on
the certificates of \cref{sec:proof} and \cref{app:exact}, which can be re-run from the archive.

\end{document}